\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=148mm,textheight=234mm,centering,headsep=15pt]{geometry}
\usepackage{amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={A Lean-verified bound for digit changes of quadratic irrationals},pdfauthor={Enzhe Cai},pdfkeywords={digit changes, quadratic irrationals, signed digits, modular convolution}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbf F_p}
\newcommand{\Z}{\mathbf Z}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cD}{\mathcal D}
\newcommand{\cB}{\mathcal B}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\nbdc}{nbdc}
\allowdisplaybreaks[1]
\begin{document}
\title[Digit changes of quadratic irrationals]{A Lean-verified bound for digit changes\\ of quadratic irrationals}
\author{Enzhe Cai}
\date{Version 2, December 23, 2026}
\begin{abstract}
We give a Lean~4 proof of a lower bound for digit changes of real
quadratic irrationals in any fixed integer base. For each fixed shift
$P\ge1$, the number of indices $1\le i\le N$ with $a_i\ne a_{i+P}$
is $\gg(\log N)^{7/2}/(\log\log N)^{9/2}$. This includes the decimal
digits of $\sqrt{2}$. Moenius obtained a stronger bound for all real
algebraic irrationals. Our proof uses a direct induction on the precision
of a convolution equation over $\mathbf F_p$. It yields a uniform jump
estimate for every prime $p\ge5$ and every nonzero target. A six-vertex
polynomial identity supplies the cancellation step. In a separate
algebraic result we determine the ideal of relations on the weights
of a matching imposed by the four-vertex hafnians over the integers.
\end{abstract}
\maketitle

\section{Introduction and results}\label{sec:intro}

We give a formalized proof by modular convolution. Of two earlier
preprints by Moenius \cite{M1,M2}, the second yields a stronger result
even for signed digits (Subsection~\ref{sec:comp}). Our proof is
independent of both results.

Write $\sqrt{2}=1+\sum_{i\ge1}a_i10^{-i}$ with $0\le a_i\le9$. We
fix a positive integer $P$ and count the indices among the first $N$
at which the digit differs from the one $P$ places later,
\[
 U_P(N)=\#\{1\le i\le N:a_i\ne a_{i+P}\}.
\]
For $P=1$ this counts adjacent changes. A run of nines contributes
no internal changes. Passing to digit differences turns this observation
into cancellation in a signed expansion.

Throughout, $N$ is a positive integer and $\log$ is the natural logarithm. Put
\[
             \Phi(N)=\frac{(\log N)^{7/2}}{(\log\log N)^{9/2}}
             \qquad (N\ge 3).
\]
The constants in $\ll$ and $\gg$ and the thresholds for $N$ are
absolute except for the indicated dependences.

\begin{theorem}\label{thm:main}
Fix positive integers $u$ and $B$. For any sequence of integers
$(d_i)_{i\ge0}$ satisfying
\[
 |d_i|\le B,\qquad \sum_{i\ge0}d_i10^{-i}=u\sqrt{2},
\]
we have, uniformly in the sequence,
\begin{equation}\label{eq:goal}
 D(N):=\#\{1\le i\le N:d_i\ne0\}\gg_{u,B}\Phi(N).
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:decimal}
For every fixed positive integer $P$, we have
$U_P(N)\gg_P\Phi(N)$ for all sufficiently large $N$.
\end{corollary}
\begin{proof}
Take $u=10^P-1$. Shifting the decimal point of $\sqrt{2}$ by $P$
places and subtracting the original expansion gives
\[
 (10^P-1)\sqrt{2}=\fl{10^P\sqrt{2}}-1
             +\sum_{i\ge1}(a_{i+P}-a_i)10^{-i}.
\]
Its coefficients are bounded in terms of $P$, and its support at positive
indices has the required size by Theorem~\ref{thm:main}.
\end{proof}

\subsection{Comparison with previous bounds}\label{sec:comp}
Moenius \cite[Theorem~3.1(b) and Corollary~3.8]{M1} proved the lower
bound of order $(\log N)^3/(\log\log N)^3$ for the support size of bounded signed
expansions of quadratic irrationals and for fixed shifts of their
ordinary digits. His subsequent
preprint \cite[Theorem~1.1]{M2} proves that for any real algebraic
irrational $\xi$ with digits $a_i$ in a fixed integer base $b\ge2$,
any fixed $A,C>0$ and all sufficiently large $n$,
\[
 T_b^{(r)}(\xi,n):=\#\{1\le i<n:a_i\ne a_{i+r}\}>(\log n)^A
 \qquad(1\le r\le(\log n)^C).
\]
With $n=N+1$, $r=P$, $A=4$ and $C=1$ this gives more than
Corollaries~\ref{cor:decimal} and~\ref{cor:quadratic}.
Both preprints preceded version~1 of this paper.

Let $\nbdc(n,\xi,b)$ count the indices $1\le j\le n$ at which the
$j$th and $(j+1)$st fractional digits of $\xi$ in base $b$ differ.
Following Bugeaud~\cite{Bu}, Bugeaud and Evertse
\cite[Theorem~3.1]{BE} proved for every real algebraic irrational $\xi$
and every integer $b\ge2$ that
\begin{equation}\label{eq:BE}
 \nbdc(n,\xi,b)\gg_{\xi,b}
       \frac{(\log n)^{3/2}}{(\log\log n)^{1/2}} .
\end{equation}
Grouping the decimal digits of $\sqrt{2}$ in blocks of length $P$ gives
\[
 \nbdc(n,\sqrt{2},10^P)\le U_P(Pn)\le P\,\nbdc(n,\sqrt{2},10^P).
\]
Indeed, two different consecutive blocks differ in at least one and at
most $P$ coordinates. For fixed $P$, the ratio of $\Phi(N)$ to the scale
in \eqref{eq:BE} is $(\log N)^2/(\log\log N)^4$, which tends to infinity.

To see why the stronger bound is uniform over signed expansions,
suppose $\xi=\sum_{j\ge0}d_jb^{-j}$ with integer coefficients bounded
in absolute value by $B$. Fix $s\ge2$ with $Bb^{-s}/(b-1)<b^{-2}$.
If $d_i,\ldots,d_{i+s-1}$ vanish, then
\[
 \operatorname{dist}(b^{i-1}\xi,\Z)\le B\sum_{j\ge i+s} b^{i-1-j}
 =Bb^{-s}/(b-1)<b^{-2}.
\]
The ordinary digits at $i,i+1$ are then both zero or both $b-1$.
Each nonzero coefficient belongs to at most $s$ such windows, so
\[
 T_b^{(1)}(\xi,N-s+2)\le sD(N).
\]
Taking $\xi=u\sqrt{2}$ and $b=10$ in \cite[Theorem~1.1]{M2} with
$A=4$ already yields a stronger estimate than \eqref{eq:goal}.
Both $s$ and the threshold are independent of the expansion.
The same reasoning applies to the signed estimate of
Section~\ref{sec:powers}.

Support bounds for ordinary digits go back to Bailey, Borwein, Crandall
and Pomerance~\cite{BBCP} in the binary case. In any integer base,
Adamczewski and Faverjon~\cite[Th\'eor\`eme~1]{AF} obtain a lower bound of
order $N^{1/d}$ for the number of nonzero digits of an algebraic
irrational of degree $d$. Kaneko~\cite[Theorem~2.2]{K16} treats bounded
nonnegative representations in Pisot and Salem bases. The coefficients
in the proof of Corollary~\ref{cor:decimal} can have either sign.

Stronger estimates for changes apply under additional arithmetic
hypotheses. Kaneko's theorem~\cite[Theorem~2.1]{K12} requires a positive
divisor of the leading coefficient of the minimal polynomial which does
not divide its constant term times $(b-1)^d$. The polynomial $X^2-2$ is
monic. For an integer base, any quadratic relation
$A_2\xi^2+A_1\xi+A_0=0$ over $\Z$ for $\xi=\sqrt{2}$ satisfies
$A_0=-2A_2$. Hence the divisibility $\pi\mid A_2$ in condition~(ii)
of Kaneko and Kawashima~\cite[Theorem~2.1]{KK} contradicts their
condition~(iii). For $\xi=u\sqrt{2}$ their support theorem
\cite[Theorem~2.4]{KK} requires $B_0 b^n\notin\Z$ for all positive $n$,
whereas its quadratic relation would give $B_0=-2u^2B_2\in\Z$.

Goel \cite[Theorem~1.3]{Go} gives effective bounds on individual runs
of equal digits, including a bound uniform in the base. For comparison,
Yu \cite[Corollary~1.4(b)]{Yu1} proved a
superlogarithmic lower bound for adjacent digit changes of $\pi$ in
every fixed base. Darling \cite[Theorem~D]{Dar} obtained a quantitative
bound uniform in the base. Yu \cite[Corollary~1.5]{Yu2} also treated
the Hamming distance from the digits of $\pi$ to sequences with at most
two distinct aligned blocks at
each power of a fixed scale. These results concern a transcendental
constant.

\subsection{Outline}
The framework of prefix residues, convolution and Frobenius
dilation also occurs in Moenius \cite[Section~3, especially
Lemmas~3.2 and~3.3]{M1}. We derive the two error bounds together by
estimating integer tails. Consider first the decimal case. We compare the square of the signed series with its $p$th
power for primes $p\equiv3\pmod8$. The truncated identities hold exactly outside a small
set of cutoffs. Modulo $p$ they give a constant convolution and
a change of sign under dilation by $p$.

The local estimate, Theorem~\ref{thm:local}, concerns a step function
satisfying the dilation law exactly. It forces $\gg K^{3/2}$ jumps per
multiplicative period at error $p^{-K}$. To see where $3/2$ enters,
suppose a period contains $m<cK^{3/2}$ jumps. Induction at two lower
precisions produces $\gg c^2K^4$ representations. Grouping them by
$O(m^2)$ pairs leaves $\gg K$ distinct scales for a single pair. From
these scales we construct a graph with $\gg K^2$ nonzero edges. The
exceptional count for the four-vertex relations includes an
$O(Km^2)$ term, bounded by $O(c^2K^4)$.

Finally, with $H=\log N/\log\log N$, each of $\asymp H/\log\log N$
primes produces $\gg H^{3/2}$ disjoint sequences of length $\gg H$ in
the support. Four successive moves along sequences with distinct prime
labels control their overlap. Section~\ref{sec:transfer} gives the extension to quadratic
irrationals. These estimates do not imply normality.

The six-vertex identity in Lemma~\ref{lem:six} raises a separate
algebraic question. Which integer polynomials in the weights of a
matching vanish identically modulo all four-vertex relations?
Theorem~\ref{thm:elim} determines this ideal for matchings of any size.
Its proof is independent of the digit estimates.

\subsection{Methodology and use of artificial intelligence}\label{sec:ai}
The author chose the problem, directed the investigation of the signed
expansion and the convolution method, and identified estimates for
review. OpenAI's Codex and its AI agents (GPT-6) contributed substantially
to the proofs, literature searches, verification, translations and
writing. The agents wrote and tested the Lean code. In this revision
they also compared the argument with Moenius's preprints and developed
the algebraic analysis in Sections~\ref{sec:finish}
and~\ref{sec:elim}. The final section distinguishes the formalized results
from the written arguments. The author is responsible for the manuscript
and references.

\smallskip
\noindent\emph{Version history.}
Version~1, \href{https://hexagonmath.org/2612.04144v1}{Hexagon
2612.04144v1}, appeared under the title
\emph{Digit changes in the decimal expansion of $\sqrt{2}$ via modular
convolution}. It overlooked \cite{M1,M2}. This revision corrects the
literature comparison, gives the injective path count used in Lean
and adds the sharpness and elimination results. The \href{https://github.com/caixianzhou/sqrt2-digit-changes/releases/tag/v2}{version~2 release} includes both manuscripts and the Lean sources.
\section{Two power identities and their exceptional sets}\label{sec:powers}

We give the argument with $10$ replaced by an integer $b\ge2$ and
$2$ under the radical replaced by a squarefree integer $\Delta>1$.
This will also give Corollary~\ref{cor:quadratic}. Fix $b,\Delta,u,B$
and suppose
\[
 \xi=u\sqrt{\Delta}=\sum_{i\ge0} d_i b^{-i},\qquad
 d_i\in\Z,\quad |d_i|\le B.
\]
Write $A_0=\Delta u^2$, $S_i=d_i b^{-i}$, and set
\begin{equation}\label{eq:global}
 R=\log N,\qquad L=\log R,\qquad H=R/L,\qquad
 E=\{1\le i\le N:d_i\ne0\}.
\end{equation}
Our goal in this setting is $D(N)=|E|\gg_{b,\Delta,u,B}\Phi(N)$.
For the rest of this section assume $D(N)\le R^4$, since larger
supports already satisfy the bound. Throughout the global argument
$N$ is sufficiently large in terms of $b,\Delta,u,B$, uniformly in
the expansion and the selected primes. In this section implied
constants may depend on these four parameters.

\subsection{The primes}
Put $Y=H/100$. For the decimal problem we take the primes $p\equiv
3\pmod 8$ in $[Y/2,Y]$. For general $\Delta$ we use one reduced residue
class modulo
\[
 q_0=8\prod_{\substack{\ell\mid\Delta\\ \ell\ \mathrm{odd\ prime}}}\ell
\]
on which the Legendre symbol $(\Delta/p)$ equals $-1$. For $\Delta=2$
the preceding choice works by the supplement to quadratic reciprocity.
Otherwise take the class $1$ modulo $8$, a nonzero nonsquare modulo
one odd prime divisor of $\Delta$, and $1$ modulo every other odd prime
divisor. The Chinese remainder theorem and quadratic reciprocity give
the assertion. Denote this set of primes in $[Y/2,Y]$ by $\cP$. By the
prime number theorem for a fixed arithmetic progression
\cite{Dav},
\begin{equation}\label{eq:primes}
 \Pi:=|\cP|\sim\frac{Y}{2\varphi(q_0)\log Y}
                  \asymp_\Delta \frac{R}{L^2}.
\end{equation}
We can assume $5\le p\le R$ and $p\nmid b A_0$ for every $p\in\cP$.
Then $A_0^{(p-1)/2}\equiv-1\pmod p$.

\subsection{Integer truncation errors}
For $r\in\{2,p\}$ and $0\le n\le N$ define
\[
 T_{r,n}=\sum_{\substack{i_1,\ldots,i_r\ge0\\ i_1+\cdots+i_r\le n}}
                      S_{i_1}\cdots S_{i_r},\qquad
 V_{2,n}=A_0,\qquad V_{p,n}=A_0^{(p-1)/2}\sum_{i=0}^n S_i .
\]
The errors $C_{r,n}=b^n(T_{r,n}-V_{r,n})$ are integers. The
corresponding untruncated expressions agree since $\xi^2=A_0$.

\begin{lemma}\label{lem:tails}
There is a constant $C=C(b,\Delta,u,B)$ such that for every $p\in\cP$
and $r\in\{2,p\}$,
\[
 \sum_{n=0}^N |C_{r,n}|\le [C(1+D(N))]^r\le N^{0.05}
\]
for all sufficiently large $N$.
\end{lemma}
\begin{proof}
Subtract the untruncated identity and sum the absolute contributions of
the omitted terms. All the series are absolutely convergent. An ordered
$r$-tuple of total index $s$ contributes with weight
$\sum_{0\le n\le N,\,n<s} b^{n-s}<1/(b-1)$. Among tuples with every
index at most $N$ there are at most $(1+D(N))^r$ nonzero terms, each
with coefficient of absolute value at most $B^r$.

If some index is greater than $N$, choose one such coordinate in at
most $r$ ways. The remaining coordinates can be summed without
restriction. Their contribution together with that of the chosen
coordinate is at most
\[
 rB^r\left(\frac{b}{b-1}\right)^{r-1}
      \sum_{n=0}^N b^n\sum_{i>N}b^{-i}
 = rB^r\left(\frac{b}{b-1}\right)^{r-1}
                    \frac{b-b^{-N}}{(b-1)^2}.
\]
The right side of the $p$th power identity has a tail bounded in the
same sum by
$A_0^{(p-1)/2}B(D(N)/(b-1)+b/(b-1)^2)$.
These bounds give the first inequality, absorbing $r\le2^r$ into the
constant to the power $r$. Since $r\le R/(100L)$, the logarithm of
the bound is at most $(0.04+o(1))R$. This proves the last inequality.
\end{proof}

\subsection{Convolution of step functions}
For a right-continuous step function $F$ over $\Fp$, zero on the
negative half-line and with finitely many jumps on bounded intervals,
write $\partial F(x)=F(x)-F(x-)$, including a possible jump at $0$.
For two such functions define
\begin{equation}\label{eq:star}
 (F\star G)(t)=\sum_{x+y\le t}\partial F(x)\partial G(y)
              =\sum_{x\le t}\partial F(x)G(t-x).
\end{equation}
Sums run over jumps. We use $J_M(F)$ for the number of jumps on
$[0,M]$ and $d_M(F,G)$ for the Lebesgue measure of their disagreement
there. For a function given only on $(0,M]$ the value at zero is
irrelevant to $d_M$. Write $\mathbf a$ for the function with value $a$
on $[0,\infty)$ and zero elsewhere. Bilinearity and commutativity give
\begin{equation}\label{eq:lip}
 d_M(F\star F,G\star G)\le (J_M(F)+J_M(G))d_M(F,G).
\end{equation}
Indeed, $(F+G)\star(F-G)$ vanishes outside a union of at most
$J_M(F)+J_M(G)$ translates of the disagreement set, when restricted
to $[0,M]$.

For the quadratic Frobenius relation compare \cite[Lemma~3.3(i)]{M1}.

\begin{proposition}\label{prop:mod}
For every $p\in\cP$ there is a step function $f_p$ as above, with all
jumps in $\{0\}\cup E$, and an $a_p\in\Fp^\times$, such that
\begin{equation}\label{eq:two}
        f_p(pt)=-f_p(t),\qquad (f_p\star f_p)(t)=a_p
\end{equation}
on $[0,N^{0.8}]$, each equality with an exceptional set of measure at
most $N^{0.05}$.
\end{proposition}
\begin{proof}
Take $f_p(t)=\sum_{0\le i\le\min(t,N)}S_i\bmod p$ and $a_p=A_0\bmod p$.
Reduction is defined since $p\nmid b$. By integrality and
Lemma~\ref{lem:tails}, each identity $T_{r,n}=V_{r,n}$ fails at most
$N^{0.05}$ times. For $r=2$ it gives the convolution equality on
$[n,n+1)$. For $r=p$ rotate the $p$ indices cyclically. Every orbit of
a nonconstant tuple has size $p$ and contributes zero in $\Fp$.
The constant tuples give $\sum_{i\le n/p}S_i^p=f_p(\fl{n/p})$
in the field. The right side reduces to $-f_p(n)$. With $n=\fl{pt}$
we have $\fl{n/p}=\fl{t}$, and $n\le N$ throughout the stated range
for large $N$. The exceptional measure for dilation is thus at most
$N^{0.05}/p$, and for convolution at most $N^{0.05}$.
\end{proof}

\section{A local jump estimate}\label{sec:local}

In Sections~\ref{sec:local}--\ref{sec:finish}, $p$ is any prime at
least $5$, $a\in\Fp^\times$ is fixed, $M=10p^2$, and all estimates
are uniform in $p$ and $a$. The factor
$10$ in $M$ is an absolute constant. Let $G:(0,\infty)\to\Fp$ be a
right-continuous step function with finitely many jumps on each compact
subinterval of $(0,\infty)$ and
\begin{equation}\label{eq:anti}
                         G(pt)=-G(t) \qquad(t>0).
\end{equation}
Dilation by $p$ permutes the jump set and reverses the jump amplitudes.
Every orbit of jumps meets each $[A,pA)$, $A>0$, exactly once. Denote
the common number of jumps in such an interval by $m=m(G)$. For an
integer $K\ge1$ define $G^{[K]}$ to agree with $G$ on $[p^{-2K},\infty)$
and to vanish elsewhere. Only truncated functions enter the convolution.

\begin{theorem}\label{thm:local}
There exists an absolute constant $c>0$ with the following property.
If $a\in\Fp^\times$ and
\begin{equation}\label{eq:local}
       d_M(G^{[K]}\star G^{[K]},\mathbf a)\le p^{-K},
\end{equation}
then $m\ge c K^{3/2}$.
\end{theorem}

\smallskip
\noindent\emph{Comparison with the periodic step theorem.}
For sufficiently large $p$ and nonsquare $a$, a stronger estimate follows
from \cite[Theorem~2.1]{M2}. This is the range used in
Section~\ref{sec:transfer}. To check the cutoffs, take
\[
 \lambda=p^2,\quad R_*=\fl{K/200},\quad P(X)=X^2-a,\quad A_0=2
\]
in that theorem. The polynomial has no root in $\Fp$, and $G$ is
multiplicatively $\lambda$-periodic with $2m$ jumps per period.
The function $G^{[K]}(t/p^6)$ equals $G(t)$ above its cutoff
$p^{6-2K}$. Its convolution square disagrees with $\mathbf a$ on a
set of measure at most $p^{6-K}$ in $[0,p^8]$, by scaling \eqref{eq:local}.
Change the cutoff to $\lambda^{-100R_*}=p^{-200R_*}$ to obtain $F$.
For large $K$ the two functions differ on a set of measure at most
$p^{-200R_*}$. We may assume $m\le K^2$, so together they have
$O(K^3)$ jumps on the interval. By \eqref{eq:lip},
\[
 d_{p^8}(F\star F,\mathbf a)
 \le p^{6-K}+O(K^3p^{-200R_*})\le p^{-100R_*}=\lambda^{-50R_*}.
\]
The cited theorem now gives $2m>R_*^2$ for large $K$.
Our direct induction below allows every $p\ge5$ and every $a\ne0$,
including squares. We make no priority claim for that range.

\smallskip

We prove the theorem by strong induction. First we decrease the
precision in \eqref{eq:local} while preserving information about the
locations of jumps. In a finite list of jumps, a \emph{cluster at
threshold $\lambda$} is a maximal consecutive group in which successive
gaps are at most $\lambda$. Its weight is the sum of the jump amplitudes
in $\Fp$. We call the cluster active if this weight is nonzero.

\begin{lemma}[Decreasing the precision]\label{lem:coarse}
Assume \eqref{eq:local} and $m\le K^5$. For $K$ sufficiently large
there is an $A\in[1,2]$ such that $A$ and $pA$ have distance at least
$\rho=1/(100(m+1))$ from every jump. The same $A$ works for all integers
\begin{equation}\label{eq:krange}
                  30\log_p K+20\le k\le K/16 .
\end{equation}
Let $b(k)$ count the active clusters in $[A,pA)$ at threshold $p^{-k}$,
and put $k'=\fl{k/2}$. There exists $G_k$ satisfying \eqref{eq:anti}
with $m(G_k)=b(k)$ and
\[
        d_M(G_k^{[k']}\star G_k^{[k']},\mathbf a)\le p^{-k'} .
\]
\end{lemma}
\begin{proof}
If $m=0$, \eqref{eq:anti} forces the constant function $G$ to be zero,
contradicting \eqref{eq:local}. Thus $m\ge1$. The interval $[1/3,3p]$
is covered by four consecutive fundamental intervals starting at $1/3$,
so it contains at most $4m$ jumps. Their $\rho$-neighbourhoods have
total length at most $8m\rho<1$. Choose $A$ outside these neighbourhoods
in $[1,2]$. Other jumps are farther away. Scaling shows that $pA$ is
at distance at least $p\rho$ from every jump.

Set $\lambda=p^{-k}$. Then
$m\lambda/\rho\le200K^{-20}p^{-20}$. Keep the value $G(A)$ and move the
entire weight of each cluster to its first point. Extend from $[A,pA)$
by \eqref{eq:anti} to get $G_k$. The values near both endpoints are
unchanged, so no jump is introduced at the joins. This gives the
asserted jump count. The sum of the spans of the clusters is at most
$m\lambda$, and the change is confined to those spans in $[A,pA)$.
Since
\[
         \sum_{\{j\in\Z:Ap^j\le M\}}p^j
                  \le M/(1-p^{-1})\le20p^2 ,
\]
scaling and then changing the cutoff gives
\[
 d_M(G^{[K]},G_k^{[k']})\le 20p^2m p^{-k}+p^{-2k'} .
\]
Each truncated function has at most $(2K+5)m+1$ jumps in $[0,M]$,
including the possible cutoff jump, since $M<p^4$. By
\eqref{eq:lip}, the error for the new square is at most
\begin{equation}\label{eq:prec}
       p^{-K}+16Km(20p^2m p^{-k}+p^{-2k'}).
\end{equation}
Divide by $p^{-k'}$. Using $k'\le K/32$, $k-k'\ge k/2$ and
$k'\ge k/2-1$, the quotient is at most
\begin{align*}
  p^{-K+k'}+320Km^2p^{2-k+k'}+16Km p^{-k'}
  &\le 5^{-31K/32}+320K^{-4}p^{-8}+16K^{-9}p^{-9}.
\end{align*}
This tends uniformly to zero. In particular $b(k)>0$ by the same
constant-function argument.
\end{proof}

\subsection{Representatives and additional representations}
Take two integers $k_2\le k_1$ in \eqref{eq:krange}, with the same $A$
as in Lemma~\ref{lem:coarse}. Write $b_i=b(k_i)$, $\lambda_i=p^{-k_i}$
and $F=G^{[K]}$. Choose a representative $x$ in each active
$\lambda_1$-cluster as follows. As the threshold decreases the cluster
splits only finitely often. At every split retain an active child, which
exists by additivity of weights. The final singleton belongs to an
active cluster at every smaller positive threshold. Representatives are
original jumps at pairwise distances greater than $\lambda_1$.

\begin{lemma}\label{lem:extra}
Under the hypotheses of Lemma~\ref{lem:coarse}, for all but at most
$44mk_2$ pairs $(x,r)$ with $x$ a representative and
$r\in\Z\cap[K/8,K/4]$, the following holds. For each active
$\lambda_2$-cluster with first and last points $u_1,v_1$, set
\[
   w=p^{-r},\qquad \delta_r=w\lambda_2,\qquad
   I^*=[x+wu_1-\delta_r/3,\ x+wv_1+\delta_r/3].
\]
There are jumps $s,t$ of $G$, both above the cutoff of $F$, satisfying
\begin{equation}\label{eq:extra}
 \begin{gathered}
 s\ge t,\qquad s+t\in I^*,\qquad 1/3\le s\le3p,\\
 \tfrac12 p^{-r}\le s+t-x\le 3p^{1-r},\qquad
              0<x-s\le t\le 2(x-s).
 \end{gathered}
\end{equation}
For fixed $x,r$, the intervals $I^*$ are pairwise disjoint.
\end{lemma}

\begin{proof}
Exclude $(x,r)$ if some jump $z$ of $G$ satisfies
\begin{equation}\label{eq:near}
                 \delta_r/20\le |z-x|\le 20p w .
\end{equation}
Since $20p^{1-K/8}=o(\lambda_1)$ uniformly, a jump can affect at most
one representative even as $r$ varies. The relevant $z$ lie in
$[1/3,3p]$. For fixed $z\ne x$ the possible $r$ are in an interval
of length $k_2+\log_p(400p)$, hence there are at most $k_2+10$ of
them. Thus at most $4m(k_2+10)\le44mk_2$ pairs are excluded.

Fix a remaining pair. The jumps at distance less than $\delta_r/20$
from $x$ form precisely the cluster of $x$ at threshold $\delta_r/10$.
They lie in $[A,pA)$, since $\lambda_2=o(\rho)$, and all other jumps
are at distance greater than $20pw$ from $x$. This cluster is active
by the representative property since $\delta_r/10<\lambda_1$.

The intervals $I^*$ lie in $(0,M)$ and are disjoint because the gaps
between clusters exceed $\lambda_2$. Pair the small cluster of $x$
with the jumps of the chosen cluster scaled by $w$. The two groups
are disjoint and lie above $p^{-2K}$, since $w\le p^{-K/8}$,
$w\ge p^{-K/4}$ and $1\le A\le2$. The sums lie in
\[
      [x+wu_1-\delta_r/20,\ x+wv_1+\delta_r/20].
\]
In $F\star F$ their total jump, counting both orders, is $2(-1)^r$
times the product of the two original cluster weights, hence nonzero.

Conversely, suppose two jumps of $F$ sum into $I^*$, with the larger
jump location in the small cluster of $x$. The smaller location divided
by $w$ lies in
$[u_1-\lambda_2/2,v_1+\lambda_2/2]\subset[A,pA)$. In particular the
smaller location is at least $w/2>p^{-2K}$. By dilation and the gap
condition it comes from the chosen cluster. This accounts for all such
pairs, including when $u_1=v_1$.

If there were no further representation in $I^*$, the convolution
would have different constant values on two end intervals of lengths
at least $\delta_r/4$. Both lengths exceed $p^{-K}$, since
$r+k_2\le5K/16$. This contradicts \eqref{eq:local}. Choose an additional
pair $s\ge t$ in $F$ with $s+t\in I^*$. Then
$w/2\le s+t-x\le3pw$, giving $1/3\le s\le3p$. Thus $s$ is an
original jump, and by \eqref{eq:near} and the converse just proved,
$|s-x|>20pw$. Positivity of $t$ forces $s<x$. Now
$t=x-s+(s+t-x)$ has the bounds in \eqref{eq:extra} and is also above
the cutoff.
\end{proof}

\section{From the induction hypothesis to a weighted graph}\label{sec:graph}

We now work under the induction hypothesis of Theorem~\ref{thm:local}
at every positive integer less than $K$. We assume \eqref{eq:local}
and, for a constant $0<c\le1$ to be fixed in Section~\ref{sec:finish},
suppose that
\begin{equation}\label{eq:contra}
                           m<cK^{3/2}.
\end{equation}
Every lower threshold on $K$ before the choice of $c$ will be
independent of $c$. Fix the constants in the order
\[
 c_1=3000^{-3/2},\qquad
 0<\delta<\min(1/1000,c_1/900),\qquad c_2=(\delta/3)^{3/2}.
\]
Put $k_1=\fl{K/1000}$ and $k_2=\fl{\delta K}$. Both lie in
\eqref{eq:krange} for all large $K$, using $\log_p K\le\log_5 K$.
Then $\fl{k_1/2}\ge K/3000$ and $\fl{k_2/2}\ge\delta K/3$.
Lemma~\ref{lem:coarse} makes the induction hypothesis applicable to
both new functions, with the same nonzero $a$. Consequently
\begin{equation}\label{eq:bi}
              b_1\ge cc_1 K^{3/2},\qquad b_2\ge cc_2 K^{3/2}.
\end{equation}

\begin{lemma}\label{lem:manyq}
There are jumps $U,V$ of $G$ in $[1/3,3p]$ and $[A,pA)$ respectively,
and a set $\cQ$ of integers in $[10,k_1+4]$ of size at least $c_3K$,
where $c_3=c_1c_2/720$, with the following property. For every $q\in\cQ$
there is a representative $x_q$ from Section~\ref{sec:local} such that
\begin{equation}\label{eq:q}
                |x_q-U-p^{-q}V|\le3p^{1-K/8}.
\end{equation}
\end{lemma}
\begin{proof}
There are at least $K/9$ possible integers $r$ for large $K$. By
Lemma~\ref{lem:extra}, \eqref{eq:contra} and \eqref{eq:bi}, at least
\[
       Kb_1/9-50mk_2\ge cc_1K^{5/2}/18
\]
pairs $(x,r)$ remain. For every remaining pair and every active
cluster at threshold $\lambda_2$, choose one additional representation. This gives at least
$c^2c_1c_2 K^4/18$ triples consisting of a representative, an exponent
$r$ and a cluster.

Write the smaller summand uniquely as $t=p^{-q}v$ with $q\in\Z$ and
$v$ a jump in $[A,pA)$. Given $s,v,q$, the bound
$|s+p^{-q}v-x|\le3p^{1-K/8}=o(\lambda_1)$ determines at most one
representative. The lower and upper bounds on $s+t-x$ in
\eqref{eq:extra} allow at most $2+\log_p(6p)\le5$ integers $r$.
For fixed $x,r$ the sum $s+t$ lies in at most one interval $I^*$,
which determines the cluster. Thus each $s,v,q$
accounts for at most five triples.

There are at most $4m^2$ choices of $(s,v)$. Since $p^{-q}v\le4p$
and $v\ge1$, we have $q\ge-1$. At most eleven integers $q<10$ can
occur. For $q>k_1+4$ the inequality $0<x-s\le2p^{1-q}<\lambda_1/3$
determines at most one $x$ given $s$. Now $p^{-q}v\in[x-s,2(x-s)]$
allows at most one such $q$ for fixed $s,v$. The loss at the two ends
is at most $4m^2(11+1)5=240m^2$. For $K\ge8640/(c_1c_2)$ this costs
at most half the triples. Dividing the remaining lower bound by
$5\cdot4m^2\le20c^2K^3$ gives the asserted cardinality for one pair
$(U,V)$. In particular $c_3$ is independent of $c$.
\end{proof}

\subsection{Two separated families}
Fix an integer $\ell$ so large that $61/\ell<c_3/4$.
Among $1\le q\le K$, at most $61(K/\ell+1)$ lie within cyclic distance
$30$ of $0$ modulo $\ell$. For large $K$ this is less than $c_3K/2$.
Some residue $r_0$ therefore satisfies
\[
 30<r_0<\ell-30,\qquad
 \cQ'=\{q\in\cQ:q\equiv r_0\pmod\ell\},\qquad
 |\cQ'|\ge c_3K/(2\ell).
\]
We take as vertices two families of labelled numbers, called atoms.
\begin{align*}
 X_i&=Up^{-i} &&(0\le i\le k_1,\ i\equiv0\pmod\ell),\\
 Y_j&=Vp^{-j} &&(0\le j\le 2k_1+4,\ j\equiv r_0\pmod\ell).
\end{align*}
Their total number $n$ is at most $3k_1+6\le K$. Draw a candidate edge
from $X_i$ to $Y_{i+q}$ for every allowed $i$ and every $q\in\cQ'$.
The endpoints recover $i,q$. Since there are at least $K/(1000\ell)$
choices of $i$, the number of these distinct edges is at least
\begin{equation}\label{eq:gamma}
               2\gamma K^2,\qquad \gamma=\frac{c_3}{4000\ell^2}.
\end{equation}

For a subset $A'$ of the vertices, let $\sigma(A')$ be the sum of their
values. We record a separation estimate in a form that also applies
to shifted atoms. A shift adds a nonnegative multiple of $\ell$ to
an atom's exponent, leaving its factor $U$ or $V$ unchanged.

\begin{lemma}\label{lem:sep}
Distinct subsets of at most four vertices have sums separated by more
than $10p^{-0.004K}$. In a signed sum of at most $24$ shifted atoms
with exponents at most $0.015K$, absolute value below $p^{-0.02K}$
implies cancellation at every exponent and within each family.
\end{lemma}
\begin{proof}
Exponents in the two families retain their distinct residue classes.
After terms of the same exponent are collected, different exponents
are separated by at least $30$. If the first surviving exponent is $j$,
the absolute value of the sum is at least
\[
               p^{-j}(1/3-72p^{-29})\ge p^{-j}/4,
\]
since $1/3\le U,V\le3p$. This proves the second assertion. For the
first, take the difference of the two subset sums. Some term survives
and $j\le2k_1+4$, giving the stated stronger separation for large $K$.
\end{proof}

\subsection{A common precision}
For each integer $h\in[0.09K,0.105K]$ put $\eta=p^{-h}$.
Call a pair $\{i,j\}$ of distinct vertices bad if a jump $s$ of
$F=G^{[K]}$ satisfies
\begin{equation}\label{eq:bad}
        \eta/1000\le |s-\sigma(\{i,j\})|\le1000\eta.
\end{equation}
Here and below $i,j$ may label any vertices, including two in the same
family. All the indicated neighbourhoods lie in $(0,M)$ by
Lemma~\ref{lem:sep} and the bound $U,V\le3p$.

\begin{lemma}\label{lem:edges}
One can fix $h$ so that the set $\cB$ of bad pairs has size at most
$2000m$. For each remaining pair define
\[
 w_{ij}=\sum_{|s-\sigma(\{i,j\})|<\eta/1000}\partial F(s).
\]
Every candidate edge outside $\cB$ has nonzero weight. For all
sufficiently large $K$ these edges number at least $\gamma K^2$.
\end{lemma}
\begin{proof}
There are at most $(2K+5)m+1\le3Km$ jumps of $F$ on $[0,M]$. By
Lemma~\ref{lem:sep}, even over the full range of $h$ a jump can
trigger \eqref{eq:bad} for at most one pair. A nonzero distance
restricts $h$ to an interval of length $6\log_p10<9$ and a zero
distance never triggers \eqref{eq:bad}. There are at least $0.014K$
admissible integers $h$ for large $K$. Averaging gives
$|\cB|\le27Km/(0.014K)\le2000m$. Fix this $h$ for all that follows.

For a good candidate edge $(X_i,Y_{i+q})$ the jump $p^{-i}x_q$
lies within $\eta/10000$ of its sum by \eqref{eq:q}, since
$3p^{1-K/8}=o(\eta)$. It lies above the cutoff. The jumps at distance
less than $\eta/1000$ from the sum form a single complete cluster at
threshold $\eta/100$. Indeed their diameter is smaller than that
threshold and \eqref{eq:bad} leaves a gap on either side.
Multiplication by $p^i$ takes this cluster into $[A,pA)$ and gives the
full cluster of $x_q$ at threshold $p^i\eta/100$. To see this at the
boundaries, $x_q$ has distance at least $\rho$ from the endpoints,
$1001p^i\eta=o(\rho)$, and the neighbourhood before multiplication is
entirely above $p^{-2K}$. The new threshold is smaller than
$\lambda_1$. By the choice of representative the weight is nonzero,
and dilation changes it only by a sign. Finally
$2000m\le\gamma K^2$ once $2000/\sqrt K\le\gamma$, by
\eqref{eq:contra}. Apply \eqref{eq:gamma}.
\end{proof}

\section{Four-term sums and their pairings}\label{sec:four}

For a four-element set whose six pairs are good, define the sum of
the three products on complementary pairs by
\begin{equation}\label{eq:haf}
        H_{ijkl}=w_{ij}w_{kl}+w_{ik}w_{jl}+w_{il}w_{jk}.
\end{equation}
We prove that this sum vanishes outside two explicitly bounded
exceptional families. The main issue is that a sum of two
jumps can be close to a four-term sum without an evident pairing.
We first prove an elementary fact about polynomials that will identify
the possible decompositions.

\begin{lemma}[Splitting a moving sum]\label{lem:split}
Let $I\subset\{0,\ldots,d\}$ contain $0$ and $d$, with $|I|\ge40$.
For each $u\in I$ let $V_u\in\Z[Z]^2$ have exactly four nonzero
coefficients, all equal to $1$, counting a position as a coordinate
and an exponent. Assume
\begin{equation}\label{eq:poly}
            (1-Z^d)(V_0-V_u)=(1-Z^u)(V_0-V_d)
                       \quad (u\in I).
\end{equation}
There exist $P_0,Q\in\Z[Z]^2$ with $V_u=P_0+Z^u Q$ for $u\in I$.
All nonzero coefficients of $P_0,Q$ equal $1$, and the two summands
have disjoint supports at every such $u$.
\end{lemma}

\begin{proof}
Reduce $V_0-V_d$ modulo $Z^d-1$ in each coordinate. By
\eqref{eq:poly} the resulting vector is invariant under cyclic shifts
by all $u\in I$. These shifts have at least $|I|-1\ge39$ distinct
residues. A nonzero coefficient would therefore give at least $39$
nonzero positions, although reduction of the difference leaves at
most eight. It follows that
\[
         Q=(V_0-V_d)/(1-Z^d)\in\Z[Z]^2,\qquad P_0=V_0-Q .
\]
Back in $\Z[Z]$, cancel $1-Z^d$ in each coordinate of
\eqref{eq:poly} to obtain the stated decomposition.

Order the support of $Q$ by increasing exponent, breaking ties by
coordinate. If there are at least five positions, consider the first
five. The $j$th of them can belong to $\supp(Z^uQ)$ for at most $j$
nonnegative shifts $u$, since its preimage must be in the same
coordinate with exponent no larger. As $1+\cdots+5=15<40$, some
$u\in I$ avoids all five. The two supports have equal size, so their
symmetric difference has at least ten positions. This contradicts
$Q-Z^uQ=V_0-V_u$.

Thus $|\supp Q|\le4$ and $|\supp P_0|\le8$. Each pair of positions
of $P_0,Q$ can give an intersection for at most one shift. There are
at most $32$ such shifts, so one $u\in I$ has disjoint supports. Using
$V_u$ at that shift shows that all nonzero coefficients are $1$ and
there are four in total. An intersection for any other $u\in I$ would
give a coefficient $2$.
\end{proof}

\begin{proposition}\label{prop:pair}
With the vertices and precision of Section~\ref{sec:graph}, there
are families $\cD_0,\cD_1$ of four-element sets with
\begin{equation}\label{eq:exc}
             |\cD_0|\le6K^2m,\qquad |\cD_1|\le39Km^2\ell
\end{equation}
such that every four-element set outside their union whose six pairs
are good satisfies $H_{ijkl}=0$.
\end{proposition}

\begin{proof}
Let $A'$ be any four-element set and $T=\sigma(A')$. First put $A'$
in $\cD_0$ if $T$ lies within $p^{-0.004K}$ of a jump of $F$, or if
a three-element subset of $A'$ has sum within $100\eta$ of a jump.
All relevant jumps lie in $[0,M]$. By Lemma~\ref{lem:sep}, each jump
is close to at most one sum of each type, and a triple extends to at
most $n$ four-element sets. Hence
$|\cD_0|\le3Km(1+n)\le6K^2m$.

\smallskip
\noindent\emph{Grouping representations.}
For each $A'\notin\cD_0$ consider all pairs of jumps $s\ge t$ of $F$
such that
\begin{equation}\label{eq:rep}
                             |s+t-T|\le10\eta .
\end{equation}
Then $s\le12p+10\eta$ and $t>p^{-0.004K}-10\eta$. In particular
both are genuine jumps of $G$. Write uniquely
\[
   s=p^{-\alpha}S,\qquad t=p^{-\beta}S',\qquad 1\le S,S'<p .
\]
Here $S,S'$ are jumps of $G$ in $[1,p)$ and
$-5\le\alpha\le\beta\le0.005K$ for large $K$. For example $\beta>0.005K$
would imply $t<p^{1-0.005K}$, contradicting its lower bound.

Put $v=\beta-\alpha$. Group all representations by the four data
$(S,S',\alpha,v\bmod\ell)$. For fixed data and fixed $v$, the two jumps
are determined, and Lemma~\ref{lem:sep} gives at most one $A'$.
There are at most $m^2K\ell$ groups. Call a group short if fewer than
$40$ different $v$ occur. Let $\cD_1$ consist of all sets represented
in at least one short group. Then $|\cD_1|\le39Km^2\ell$.
We classify all groups once. When analyzing a long group we keep every
one of its original representations, even if its set also occurs in a
short group. Thus we discard four-element sets only from the conclusion,
never from the data used to prove the polynomial identities.

\smallskip
\noindent\emph{From real numbers to polynomials.}
Fix a long group and let $v_0$ be its least $v$. The integers
$u=(v-v_0)/\ell$ form a set $I$ with minimum $0$, maximum $d$ and
$|I|\ge40$. With $z=p^{-\ell}$ and $t_0=p^{-\alpha-v_0}S'$, its sums
$T_u$ satisfy
\begin{equation}\label{eq:long}
          T_u=s+z^u t_0+\epsilon_u,\qquad |\epsilon_u|\le10\eta.
\end{equation}
Represent $X_i$ by $(Z^{i/\ell},0)$ and $Y_j$ by
$(0,Z^{(j-r_0)/\ell})$. Write $V_u$ for the sum of the four associated
vectors. Each has four coefficients $1$. For the fixed jumps $U,V$ set
\[
             \mathcal E(W_1,W_2)=U W_1(z)+Vp^{-r_0}W_2(z).
\]
Then $\mathcal E(V_u)=T_u$.

On subtracting \eqref{eq:long} from its value at $0$ and eliminating
$t_0$ using $u=d$, we obtain
\[
       |(1-z^d)(T_0-T_u)-(1-z^u)(T_0-T_d)|\le40\eta.
\]
Expand the corresponding polynomial
difference in \eqref{eq:poly}. The unshifted occurrences of $V_0$
cancel, leaving at most $24$ signed atoms. Each added shift is one of
$0,u\ell,d\ell$ and every resulting exponent is at most
\[
           2k_1+4+0.005K+5<0.015K ,
\]
since $d\ell$ is the difference between two admissible values of $\beta$.
As $40\eta<p^{-0.02K}$, Lemma~\ref{lem:sep} forces exact cancellation
at each exponent in each family. This proves \eqref{eq:poly} over the
integers.

\smallskip
\noindent\emph{Recovering the two pairs.}
Apply Lemma~\ref{lem:split} and put $s_*=\mathcal E(P_0)$,
$t_*=\mathcal E(Q)$. Since $T_u=s_*+z^ut_*$, the two instances
$u=0,d$ of \eqref{eq:long} imply
\[
   |t_0-t_*|\le\frac{20\eta}{1-z^d}\le25\eta,\qquad
   |s-s_*|\le35\eta .
\]
Thus for each representation the two jumps are within $35\eta$ of
the two corresponding subset sums, since $z^u\le1$. Neither subset
is empty by the lower bound for $t$. A split of sizes $1$ and $3$
would have placed the set in $\cD_0$. The two subsets therefore both
have size two. This proves the required pairing for every representation
of any set outside $\cD_0\cup\cD_1$.

\smallskip
\noindent\emph{The jump of the convolution.}
Suppose now that all six pairs are good. By \eqref{eq:bad}, the
distances just bounded by $35\eta$ are actually less than $\eta/1000$.
Conversely, choosing jumps in the two such neighbourhoods of any
complementary pair of sums gives a sum within $\eta$ of $T$. These six
neighbourhoods are disjoint by Lemma~\ref{lem:sep}, so each ordered
representation is counted exactly once, and the two orders are distinct.
The total jump of $F\star F$ across $[T-10\eta,T+10\eta]$ is therefore
$2H_{ijkl}$. This interval lies in $(0,M)$, and its two outer intervals
of length $9\eta$ contain no jumps in their interiors. Both constant
values must equal the target in \eqref{eq:local}, since $9\eta>p^{-K}$.
The total jump is zero. Dividing by $2$ in $\Fp$ proves the result.
\end{proof}

\section{Six vertices and completion of the induction}\label{sec:finish}

\begin{lemma}[Six vertices]\label{lem:six}
Assign symmetric edge weights $w_{ij}$ on six vertices in a commutative
ring with identity. If $H_{1ijk}=0$ for $2\le i<j<k\le6$, with $H$
as in \eqref{eq:haf}, then
\begin{equation}\label{eq:cert}
                        6 w_{12}^3 w_{34} w_{56}^2=0 .
\end{equation}
In an integral domain in which $6\ne0$, at least one of the three
weights $w_{12},w_{34},w_{56}$ vanishes.
\end{lemma}
\begin{proof}
Put $b_0=w_{12}$, $x_i=w_{1i}$ and $y_i=w_{2i}$ for $3\le i\le6$.
Write
\[
 Z_{ij}=x_iy_j+x_jy_i,\qquad
 D_{ijk}=2(x_ix_jy_k+x_ix_ky_j+x_jx_ky_i).
\]
First, $Z_{ij}=-b_0w_{ij}$. Also,
\[
 D_{ijk}=x_iH_{12jk}+x_jH_{12ik}+x_kH_{12ij}-b_0H_{1ijk}=0
 \qquad(3\le i<j<k\le6).
\]
Collecting the terms of three linear combinations gives
\begin{align*}
 A_1&=x_6D_{345}+x_5D_{346}=2x_3x_4Z_{56}+4x_5x_6Z_{34},\\
 A_2&=x_4D_{356}+x_3D_{456}=4x_3x_4Z_{56}+2x_5x_6Z_{34},\\
 A_3&=y_6D_{345}+y_5D_{346}=2Z_{34}Z_{56}+4x_3x_4y_5y_6 .
\end{align*}
Hence $2A_2-A_1=6x_3x_4Z_{56}$, whence
\[
             6Z_{34}Z_{56}^2
                 =3 Z_{56}A_3-2y_5y_6(2A_2-A_1)=0 .
\]
Substitution and negation give \eqref{eq:cert}. No cancellation of a
weight was used. The last assertion follows from the zero-product
property.
\end{proof}

\begin{remark}\label{rem:wilson}
The occurrence of $6$ is also related to the inclusion matrix of pairs
versus triples. Put $T=\{2,\ldots,6\}$ and
$u_{ij}=w_{ij}\prod_{a\in T\setminus\{i,j\}}w_{1a}$ for $i,j\in T$,
$i\ne j$. Multiplying $H_{1ijk}=0$ by the two remaining factors
$w_{1a}$ gives $u_{ij}+u_{ik}+u_{jk}=0$. The coefficient matrix is
the transpose of $W_{2,3}(5)$. Its integer diagonal form has entries
$3,2,1$ of multiplicities $1,4,5$ respectively
\cite[Theorem~2]{Wilson}. The change-of-basis matrices are unimodular,
so $6u_{ij}=0$ over any commutative ring. In fact Wilson's result also
yields the certificate by a short calculation. Use $u_{56}=b_0x_3x_4w_{56}$
and $A_3=2b_0^2w_{34}w_{56}+4x_3x_4y_5y_6=0$ to get
\[
  6b_0^3w_{34}w_{56}^2=3b_0w_{56}A_3-2y_5y_6(6u_{56})=0.
\]
The direct elimination in Lemma~\ref{lem:six} uses only polynomial
identities.
\end{remark}

\begin{lemma}[Avoiding forbidden subsets]\label{lem:avoid}
In a simple graph with $n$ vertices and $e$ edges, forbid a family
$\cB$ of pairs and a family $\cD$ of four-element subsets. The number
of ordered triples of disjoint edges whose endpoints contain no
forbidden subset is at least
\begin{equation}\label{eq:count}
        e^3-15n^5-30|\cB|n^4-360|\cD|n^2 .
\end{equation}
\end{lemma}
\begin{proof}
Fix one orientation for each edge. Record the endpoints of an ordered
triple of edges in order, allowing repetition. This gives $e^3$ distinct
six-tuples. Equality in any two slots accounts for at most
$\binom62 n^5$ tuples in all. For a specified forbidden pair there are
$6\cdot5$ ways to place its two elements and at most $n^4$ choices for
the other slots. For a specified four-element set the corresponding
bound is $6\cdot5\cdot4\cdot3\,n^2$. The union bound proves
\eqref{eq:count}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Apply Lemma~\ref{lem:avoid} to the good candidate edges of
Lemma~\ref{lem:edges} and the families $\cB$ and
$\cD=\cD_0\cup\cD_1$ from Proposition~\ref{prop:pair}.
Every four-element set containing a bad pair is already excluded
by the pair condition. Using $n\le K$, $e\ge\gamma K^2$ and
\eqref{eq:exc}, the number of remaining choices is at least
\begin{align}
 &\gamma^3K^6-15K^5-62160mK^4-14040\ell K^3m^2 \notag\\
 &\hspace{1cm}\ge K^6\left(\gamma^3-\frac{15}{K}
               -\frac{62160c}{\sqrt K}-14040\ell c^2\right).
 \label{eq:remain}
\end{align}
In particular the bound for $|\cD_1|$ is $39c^2\ell K^4$, which
must be controlled through its coefficient.

We specify the order of choices to make the induction explicit.
Fix $c_1,\delta,c_2,c_3,\ell,\gamma$ in Section~\ref{sec:graph} in that
order. Take an integer $K_0$ covering all previous lower thresholds,
large enough that for $K>K_0$,
\[
       2000/\sqrt K\le\gamma,\qquad
             15/K+62160/\sqrt K<\gamma^3/4.
\]
All these choices are independent of $p$ and $c$. Finally fix
\[
             0<c\le\min\left(1,K_0^{-3/2},
                          \sqrt{\frac{\gamma^3}{56160\ell}}\right).
\]
For $K\le K_0$ the conclusion follows from $m\ge1$. At $K>K_0$,
assume the result for smaller positive integers. If \eqref{eq:contra}
holds, the preceding construction applies and \eqref{eq:remain}
exceeds $\gamma^3 K^6/2$.

Label the resulting three disjoint edges $12,34,56$. All fifteen pairs
are good, so all weights are defined at the same precision. All
fifteen four-element sets satisfy \eqref{eq:haf} with value zero.
The ten relations containing vertex $1$ suffice for Lemma~\ref{lem:six}.
The three selected weights are nonzero, in contradiction to
\eqref{eq:cert} in $\Fp$ for $p\ge5$. This closes the induction.
\end{proof}

\subsection{Sharpness on six vertices}
For comparison with \cite[Proposition~5.4]{M2}, work over a field in
the ring with commuting variables $z_i$ and relations $z_i^2=0$.
For $f=\sum_{i<j}w_{ij}z_i z_j$, the coefficient of
$z_i z_j z_k z_l$ in $f^2$ is $2H_{ijkl}$.
For degree two and the second power, the cited proposition rules out
a sufficiently large matching if $f^2=0$, in characteristic zero or
greater than $5$. Lemma~\ref{lem:six} uses ten equations on six vertices
and applies in characteristic $5$ as well.

\begin{proposition}\label{prop:sharp}
For the fixed monomial $w_{12}^3 w_{34} w_{56}^2$, the integers
annihilating it under the ten hypotheses of Lemma~\ref{lem:six}
in every commutative ring with identity are exactly $6\Z$.
Over the integers, dropping any one of the ten equations permits all
fifteen weights to be nonzero. Even imposing all fifteen equations
permits two disjoint nonzero edges.
\end{proposition}
\begin{proof}
Sufficiency follows from \eqref{eq:cert}. In $\Z/6\Z$ give an edge
weight $1$ if its endpoints have opposite parity and $4$ otherwise.
Every pairing sum is zero. Indeed, modulo $3$ all weights are $1$,
and modulo $2$ a four-set has either zero or two perfect matchings
using only opposite parities. The three specified edges have weight
$1$, proving necessity even under all fifteen equations.

To omit $H_{1ijk}=0$, set $w_{1a}=1$ for $a>1$.
Partition $\{2,\ldots,6\}$ into $\{i,j,k\}$ and its complement.
On these five vertices use weight $2$ within parts and $-1$ across.
The omitted sum is $6$, while every other triple meets both parts
and gives $2-1-1=0$. Finally, take $w_{12}=w_{13}=w_{34}=1$,
$w_{24}=-1$, and all other weights zero. The only four-set with a
nonzero product is $\{1,2,3,4\}$, where the products cancel.
\end{proof}

\section{Returning to the integer support}\label{sec:transfer}

We resume the notation of \eqref{eq:global}. For the next two results we use only that
$|E|\le R^4$, that $5\le p\le R$ for $p\in\cP$, and that
Proposition~\ref{prop:mod} holds. Write $J=\fl{10^{-4}H}$, independent
of $p$. A sequence below always has positions indexed from $0$ to $J$.

\begin{lemma}\label{lem:sequences}
There is an absolute constant $\kappa>0$ such that for every
$p\in\cP$, the set $E$ contains at least $\kappa H^{3/2}$ sequences
of the form
\begin{equation}\label{eq:geom}
    n_l=\tau p^l(1+\varepsilon_l),\qquad
    |\varepsilon_l|\le N^{-0.002}\quad(0\le l\le J)
\end{equation}
where $\tau>0$ may depend on the sequence. All points so selected for
the same prime are distinct, both within and across sequences.
\end{lemma}

\pagebreak[2]
\begin{proof}
Fix $p$, and put
\[
 j=\fl{0.70\log_p N},\qquad K=\fl{j/8},\qquad
 k=\fl{K/32},\qquad M=10p^2,\qquad F(t)=f_p(p^j t).
\]
We have $N^{0.70}/p\le p^j\le N^{0.70}$, $p^J\le N^{0.0001}$ and
$H\ll K\ll R$. In particular $p^jM<N^{0.8}$ for all large $N$.
Rescaling the jump locations in \eqref{eq:star} gives
$(F\star F)(t)=(f_p\star f_p)(p^j t)$. Thus each relation
$F(pt)=-F(t)$ and $F\star F=\mathbf a_p$ on $[0,M]$ has exceptional
measure at most
\[
                   \omega=N^{0.05}p^{-j}\le pN^{-0.65}.
\]

\smallskip
\noindent\emph{An exact dilation law.}
Extend $F|_{[1,p)}$ to $G$ on $(0,\infty)$ by \eqref{eq:anti}.
This construction adds at most one jump in $[1,p)$, so
$m(G)\le1+|E|$. Write $\mathcal X=\{t\in(0,M]:F(pt)\ne-F(t)\}$.
Moving each point to $[1,p)$ by powers of $p$ shows that the
disagreement set of $F$ and $G$ on $(0,M]$ is contained in
\[
      \bigcup_{i=1}^3 p^i\mathcal X
                  \ \cup\ \bigcup_{i\ge0}p^{-i}\mathcal X .
\]
Indeed, above the fundamental interval at most three divisions are
needed since $M<p^4$. Below it, each failed step at argument $p^i t$
puts $t$ in $p^{-i}\mathcal X$. Consequently
$d_M(F,G)\ll p^3\omega$. The functions $F,G^{[K]}$ have
$O(K(1+|E|))$ jumps in total on $[0,M]$. By \eqref{eq:lip},
\begin{align*}
 d_M(G^{[K]}\star G^{[K]},\mathbf a_p)
 &\le \omega+O\big(K(1+|E|)(p^3\omega+p^{-2K})\big)\\
 &=o(p^{-K}).
\end{align*}
Here $p^{-K}=N^{-0.70/8+o(1)}$, and all factors polynomial in $R$ are
$N^{o(1)}$. All estimates are uniform since $\log p\le L$.

\smallskip
\noindent\emph{Active clusters at a visible resolution.}
We need jumps that persist under small perturbations. We have
$m\le1+R^4\le K^5$ for large $N$, because $K\gg R/L$. Also
$k$ lies in \eqref{eq:krange}. By Lemma~\ref{lem:coarse} followed by
Theorem~\ref{thm:local} applied to $G_k$ at scale $k'=\fl{k/2}$, at
least $c(k')^{3/2}\gg H^{3/2}$ clusters in $[A,pA)$ are active at
threshold
\[
                 \lambda=p^{-k}=N^{-0.70/256+o(1)}.
\]
Thus $(m+1)\lambda\le N^{-0.002}$ and $\lambda=o(\rho)$.
In particular, the gaps between clusters exceed the error in the
dilation law, as quantified below.

\smallskip
\noindent\emph{Finding actual indices.}
For $0\le l\le J$ we have
\begin{equation}\label{eq:pullback}
 d_{2p}\big(f_p(p^{j+l}\,\cdot),(-1)^lG\big)
       \le \omega\sum_{i=0}^{l-1}p^{-i}+O(p^3\omega)=o(\lambda).
\end{equation}
In fact the $i$th dilation uses the first equation of \eqref{eq:two}
at argument $p^{j+i}t\le2p\,p^{j+J}<N^{0.8}$, and the exceptional
length scales by $p^{-j-i}$. The final comparison uses $F$ and the
untruncated $G$.

Let $[u_1,v_1]$ be the span of an active cluster. We have
$v_1-u_1\le m\lambda$. On
\[
              (u_1-\lambda/3,u_1),\qquad
              (v_1,v_1+\lambda/3)
\]
the function $G$ takes two distinct constant values, since the total
jump across the cluster is nonzero. Both intervals lie in $[A,pA)$
by the endpoint clearance. Equation~\eqref{eq:pullback} gives a point
of agreement in each interval. There must be a jump of
$f_p(p^{j+l}\,\cdot)$ between the two points. Its original location
$n_l$ lies in $E$ and satisfies
\[
 \left|\frac{n_l}{p^{j+l}u_1}-1\right|
      \le (m+1)\lambda ,
\]
as $u_1\ge1$. This is \eqref{eq:geom} with $\tau=p^j u_1$. The enlarged
spans of distinct clusters are disjoint. The intervals
$p^{j+l}[A,pA)$ are also disjoint as $l$ varies. These two facts give
all the required distinctness.
\end{proof}

The following count specializes the walk argument of Moenius
\cite[Lemma~3.5]{M1}. In fact, applying that lemma to
$\{\log_2 n:n\in E\}$ with $J_M=\fl{\log_2 N}$ in place of its $J$,
$h=1$ and $A=4$ suffices. Indeed $|E|\le J_M^4$, $p\le J_M$,
$J\ge J_M^{1/2}$, and the logarithmic error is $O(N^{-0.002})$,
less than $2^{-J_M^{2/3}}$ for large $N$. We include a four-step
proof which uses this error margin and gives distinct endpoints.

\begin{proposition}\label{prop:paths}
Under the assumptions at the start of this section,
\[
                          |E|\gg\min\{\Pi H^{5/2},H^4\}.
\]
\end{proposition}
\begin{proof}
For each prime keep $B_*=\fl{\kappa H^{3/2}}$ sequences of
Lemma~\ref{lem:sequences}. Regard them as labelled by their prime
and their sequence number. Each point of $E$ belongs to at most one
sequence of each prime. The initial number of incidences is
$\mathcal I=\Pi B_*(J+1)$. Repeatedly remove any point belonging to
at most three remaining sequences or any sequence with fewer than
$(J+1)/2$ remaining points, deleting its current incidences. Stop when
neither operation is possible. The two types of removals cost at most
$3|E|$ and $\mathcal I/2$ incidences in total. If no incidence remains,
$\mathcal I\le6|E|$, giving $|E|\gg\Pi H^{5/2}$.

Otherwise start at one surviving point $n_0$. At each of four steps
choose a remaining sequence through the current point with a prime
label not previously used. The degree is at least four, so a choice
is available. Fix a deterministic rule, such as the least available
prime. Move to any other surviving point on that sequence. There are
at least $((J-1)/2)^4$ paths.

Let $s_i$ be the signed difference of the \emph{original} sequence
positions at step $i$. Then $1\le |s_i|\le J$. For the terminal point $n_4$, \eqref{eq:geom}
gives
\[
          \frac{n_4}{n_0}=Q(1+O(N^{-0.002})),\qquad
                    Q=\prod_{i=1}^4 p_i^{s_i}.
\]
The implied constant is absolute since there are only four steps.
Both numerator and denominator of $Q$ in lowest terms are at most
$R^{4J}\le N^{0.0004}$. If two paths have the same endpoint, the ratio
$Q/Q'$ differs from $1$ by $O(N^{-0.002})$ and its denominator is at
most $N^{0.0008}$. A positive rational different from $1$ with this denominator
bound has distance at least $N^{-0.0008}$ from $1$. Thus $Q=Q'$ for
large $N$.

If two paths diverge, their first different moves use the same
prime, by the deterministic rule, and the same sequence, by disjointness.
They choose different original positions, so the signed exponents of
this prime differ. Neither path can use it again. Unique factorization
therefore gives $Q\ne Q'$, contradicting equality at a common endpoint.
Hence $|E|\ge ((J-1)/2)^4\gg H^4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The case $D(N)>R^4$ is immediate. Otherwise
Propositions~\ref{prop:mod} and~\ref{prop:paths}, with
\eqref{eq:primes}, give
\[
 D(N)\gg \min\{\Pi H^{5/2},H^4\}
        \gg_{b,\Delta,u,B} \frac{R^{7/2}}{L^{9/2}},
 \qquad
 \frac{\Pi H^{5/2}}{H^4}\asymp_\Delta (RL)^{-1/2}.
\]
The threshold can depend on $b,\Delta,u,B$, and the estimates are
uniform over the allowed expansions. This proves the signed support
bound of Section~\ref{sec:powers} and, setting $b=10$ and $\Delta=2$,
proves the theorem.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:quadratic}
Let $\xi$ be a real quadratic irrational and $b\ge2$ an integer.
Write $\xi-\fl{\xi}=\sum_{i\ge1}a_i b^{-i}$ in ordinary base $b$.
For every fixed positive integer $P$,
\[
        \#\{1\le i\le N:a_i\ne a_{i+P}\}\gg_{\xi,b,P}\Phi(N).
\]
\end{corollary}
\begin{proof}
Write $\xi=(a+t\sqrt{\Delta})/q$ with $a,t,q\in\Z$, $t\ne0$, $q>0$
and $\Delta>1$ squarefree. Set $\sigma=\operatorname{sgn}(t)$ and
$u=|t|(b^P-1)$. Subtracting fractional parts gives
\begin{align*}
 d_0&=\sigma\big[q(\fl{b^P\xi}-\fl{\xi})-a(b^P-1)\big],\\
 d_i&=\sigma q(a_{i+P}-a_i)\qquad (i\ge1),\\
 \sum_{i\ge0}d_i b^{-i}&=\sigma(b^P-1)(q\xi-a)=u\sqrt{\Delta}.
\end{align*}
All coefficients are bounded by $\max\{|d_0|,q(b-1)\}$. The signed
support bound just proved applies, and $d_i\ne0$ at precisely the
desired positive positions.
\end{proof}
\end{samepage}

The corollary gives one estimate valid for the whole quadratic class,
with constants depending on the stated parameters. Some members of
this class admit stronger bounds. For example, for $\xi=1/\sqrt{3}$
in base $2$ the polynomial $3X^2-1$ meets the hypotheses of
\cite[Theorem~2.1]{K12} with divisor $3$, giving a lower bound of
order $\sqrt{N}$ for adjacent changes.

\section{Eliminating the weights outside a matching}\label{sec:elim}

The identity in Lemma~\ref{lem:six} gives one relation supported on
three disjoint edges. We now determine all relations on a matching
when the four-vertex equations hold on every four-set. The distinction
between ten equations and all four-sets matters here. This section
does not enter the proof of the digit bound.

For $n\ge2$ let $\mathcal R_n=\Z[w_{ij}:1\le i<j\le n]$,
with $w_{ji}=w_{ij}$. Write $I_n$ for the ideal generated by
\[
 H_{ijkl}=w_{ij}w_{kl}+w_{ik}w_{jl}+w_{il}w_{jk}
 \qquad(1\le i<j<k<l\le n).
\]
These are the hafnians of the principal submatrices of order four.
Only distinct indices occur. Choose $h\ge1$ disjoint edges, with
$2h\le n$, and label their weights $X_i=w_{2i-1,2i}$ after permuting
the vertices. Set $\mathcal S_h=\Z[X_1,\ldots,X_h]$.

\begin{theorem}[Elimination on a matching]\label{thm:elim}
The contraction of $I_n$ to $\mathcal S_h$ is
\begin{equation}\label{eq:elim}
 I_n\cap\mathcal S_h
   =\big(6X_i^3X_j^2X_k,\quad 6X_i^3X_jX_kX_l\big),
\end{equation}
where the indices in each generator are pairwise distinct and all
orders are allowed. A family with too few available indices is empty.
In particular, for $h\ge3$ the least total degree of a nonzero
polynomial in the contraction is six.
\end{theorem}

The calculation with $2$-regular graphs below is related to the apolarity
of the generic symmetric determinant. Shafiei
\cite[Proposition~3.1(d)]{Sha} identifies the four-vertex hafnians
as differential operators annihilating that determinant. Her apolar
ideal includes other generators. For related pairing relations see
Creutzig and Linshaw \cite[(3.5)--(3.8)]{CL}, who allow repeated
indices, and the symplectic diagram calculus of Rubey and Westbury
\cite[Section~2]{RW}, with loop value $-2$ in rank one. We give
the integral argument here to distinguish the ideal generated by
the displayed hafnians alone from these larger systems of relations.

\begin{proof}
\emph{The two families of relations.}
Work first in $\mathcal R_n/I_n$. Lemma~\ref{lem:six}, followed by
relabelling, gives the first family in \eqref{eq:elim}. For the second,
take eight distinct vertices and use the notation $b_0,x_i,y_i,Z_{ij}$
and $D_{ijk}$ of that lemma with the outer indices now in
$\{3,\ldots,8\}$. The same equations give $b_0w_{ij}=-Z_{ij}$ and
$D_{ijk}=0$. For any distinct outer indices $i,j,k,l$,
\[
 6x_ix_jZ_{kl}
 =2(x_jD_{ikl}+x_iD_{jkl})-(x_lD_{ijk}+x_kD_{ijl})=0 .
\]
Expand just $Z_{34}$ and $Z_{56}$ in
\[
 6b_0^3w_{34}w_{56}w_{78}=-6Z_{34}Z_{56}Z_{78}.
\]
Every resulting term contains $6x_ix_jZ_{78}$ with
$i\in\{3,4\}$ and $j\in\{5,6\}$, so all vanish. This also shows that
for either family the equations through a single suitable vertex
suffice.

\smallskip
\noindent\emph{Reduction to one monomial.}
Give $w_{ij}$ multidegree $e_i+e_j$ in $\Z^n$, where the $e_i$ are
the standard basis vectors. Each generator is multihomogeneous.
Because the edges are disjoint, distinct monomials in $\mathcal S_h$
have distinct multidegrees. Projecting an expression in the generators
onto one multidegree therefore reduces the converse to
\[
 c X_1^{r_1}\cdots X_h^{r_h}\in I_n,\qquad
 c\in\Z\setminus\{0\},\qquad r_i\in\Z_{\ge0}.
\]
The evaluation in $\Z/6\Z$ from Proposition~\ref{prop:sharp} works
for any number of vertices and sends all $X_i$ to $1$. Hence
$6\mid c$. Delete the vertices outside the positive support by setting
all incident weights to zero. Every generator then either vanishes or
remains a four-vertex generator. Relabel the remaining matching so that
$r_1\ge\cdots\ge r_q\ge1$. For $q\le2$ the proposed membership is
impossible. For two edges use the last integer example in the proof of
Proposition~\ref{prop:sharp}, setting both matching weights to $1$.
For one or zero edges use the same evaluation restricted to the
remaining vertices.

\smallskip
\noindent\emph{All exponents at most two.}
In $\mathcal R_{2q}$ consider the free abelian group spanned by
monomials of multidegree $(2,\ldots,2)$. Such a monomial represents
a loopless multigraph with every vertex of degree two. A pair of
parallel edges is a cycle of length two. If $c(G)$ is the number of
cycles, extend the assignment
\[
                        G\longmapsto (-2)^{c(G)}
\]
linearly. It kills the component of $I_{2q}$ in this multidegree.
Indeed, it suffices to test a generator times a monomial of the
complementary multidegree. The latter graph has four vertices of
degree one and the rest of degree two, hence two paths and some
number $d$ of cycles. One of the three pairings closes both paths
separately, while the other two join them into one cycle. Their
values sum to $(-2)^{d+2}+2(-2)^{d+1}=0$.
But $X_1^2\cdots X_q^2$ has value $(-2)^q\ne0$.
If every $r_i\le2$, multiplication by $\prod_i X_i^{2-r_i}$
therefore contradicts the proposed membership, even with coefficient
$c$.

\smallskip
\noindent\emph{The remaining three-edge case.}
We have $q\ge3$ and $r_1\ge3$. If $q\ge4$ the monomial is divisible
by one of the second family after accounting for $6\mid c$.
If $q=3$ and $r_2\ge2$, use the first family. It remains to rule out
$cX_1^rX_2X_3\in I_6$ for $r\ge3$.
Project a putative expression in the generators onto multidegree
$(r,r,1,1,1,1)$ and expand its multipliers into monomials.
For a generator using $a$ of vertices $1,2$, the multiplier has
total degree $2r-a$ at these two vertices and $a$ at the other four.
At most $a$ incidences at the first two vertices can go to the other
four. Thus the edge $12$ has multiplicity at least $r-a\ge r-2$
in every such multiplier. Divide the polynomial identity term by term
by $X_1^{r-2}$ in $\mathcal R_6$, before passing to any quotient.
This would give $cX_1^2X_2X_3\in I_6$, already excluded.
This proves \eqref{eq:elim}.
\end{proof}

\section*{Formal verification}
The \href{https://github.com/caixianzhou/sqrt2-digit-changes/tree/v2/lean}{Lean project for version~2} extends the
\href{https://github.com/caixianzhou/sqrt2-digit-changes/tree/v1/lean}{archived version~1 sources}.
It uses Lean~4.35.0 and pins the Mathlib revision
in \texttt{lakefile.toml}. The entry point is \href{https://github.com/caixianzhou/sqrt2-digit-changes/blob/v2/lean/DigitChanges.lean}{\texttt{DigitChanges.lean}}.
The following declarations belong to the namespace \texttt{DigitChanges}.
\begin{center}
\begin{tabular}{@{}ll@{}}
Theorem~\ref{thm:main} & \texttt{main\_theorem}\\
Corollary~\ref{cor:decimal} & \texttt{decimal\_corollary}\\
Signed estimate in Section~\ref{sec:powers} & \texttt{signed\_general}\\
Theorem~\ref{thm:local} & \texttt{local\_jump}\\
Corollary~\ref{cor:quadratic} & \texttt{quadratic\_corollary}
\end{tabular}
\end{center}
In the signed statements the constant and the threshold precede the
quantifier over expansions. Fractional digits are numbered from $1$.
The general corollary takes the degree of the minimal polynomial over
$\mathbf Q$ to be $2$. The axiom reports for these declarations list
only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The project verifies the bounds. Historical comparisons and claims
about the literature are outside its scope.

\smallskip
\noindent\emph{Primes and truncation.}
The formal proof needs only $\gg R/L^2$ admissible primes up to $Y$.
For $\sqrt 2$ it uses a weighted Chebyshev estimate with the quadratic
character modulo $8$. The general proof uses the nonprincipal Jacobi
character $\chi$ attached to the positive nonsquare radicand, extended
by zero on even integers. With $\Lambda$ the von Mangoldt function,
the formal argument starts from
\[
 \sum_{n\le X}\frac{\chi(n)\log n}{n}
 =\sum_{d\le X}\frac{\chi(d)\Lambda(d)}{d}
                  \sum_{j\le X/d}\frac{\chi(j)}{j}.
\]
Bounded character sums make the left side $O_\chi(1)$ and the inner
sum $L(1,\chi)+O_\chi(d/X)$. Chebyshev's upper bound for
$\sum_{d\le X}\Lambda(d)$ and $L(1,\chi)\ne0$ give a bounded twisted
sum. Subtracting it from $\sum_{d\le X}\Lambda(d)/d=\log X+O(1)$ on
$(X/A,X]$, for a sufficiently large fixed $A$, leaves a positive
lower bound even after removing higher prime powers. This supplies
$\gg_\chi X/\log X$ primes with $\chi(p)=-1$. For the truncation
estimate the code bounds the sum of absolute errors recursively under
multiplication of formal power series. Frobenius gives the dilation law.

\smallskip
\noindent\emph{Local estimates and counting.}
The local proof represents a step function by its jumps on a fundamental
interval. It carries the same constant through the integer inequality
$K^3\le C m^2$ at both smaller scales. In Lemma~\ref{lem:split} the
formal proof first divides in the power series ring. If a prefix of
the quotient has exactly twelve nonzero positions, each of the forty
shifts overlaps it in at least four positions, since the difference
has support at most eight. The resulting $160$ incidences exceed the
$12^2$ ordered pairs of positions. This proves finite support and
allows the two binary summands to be recovered coefficient by coefficient.
The selection and induction arguments use Mathlib. The proof of the
path count fixes the next prime at each branch, as in Section~7.

\smallskip
\noindent\emph{Algebra and scope.}
The identity \texttt{FourAtom.certificate} uses only the Lean standard
library. In the namespace \texttt{DigitChanges.Sharpness},
\texttt{scalar\_iff}, \texttt{mod\_six}, \texttt{omit\_one} and
\texttt{two\_edges} verify Proposition~\ref{prop:sharp}.
The proof for eight vertices is in
\texttt{DigitChanges.\allowbreak Eight.\allowbreak certificate}.
These certificates give the two generating families in
\eqref{eq:elim} by relabelling. The general ideal equality of
Theorem~\ref{thm:elim}, in particular the converse inclusion, is a
written proof outside the formalization. The verification log records
a clean build and kernel replay of all 76 project modules.


\clearpage
\begin{thebibliography}{99}
\bibitem{AF}
B.~Adamczewski and C.~Faverjon,
\emph{Chiffres non nuls dans le d\'eveloppement en base enti\`ere des
nombres alg\'ebriques irrationnels},
C.~R. Math. Acad. Sci. Paris \textbf{350} (2012), no.~1--2, 1--4.
\doi{10.1016/j.crma.2011.12.002}.

\bibitem{BBCP}
D.~H. Bailey, J.~M. Borwein, R.~E. Crandall and C.~Pomerance,
\emph{On the binary expansions of algebraic numbers},
J. Th\'eor. Nombres Bordeaux \textbf{16} (2004), 487--518.
\doi{10.5802/jtnb.457}.

\bibitem{Bu}
Y.~Bugeaud, \href{https://numdam.org/item/RSMUP_2007__118__217_0/}{\emph{On the $b$-ary expansion of an algebraic number}},
Rend. Semin. Mat. Univ. Padova \textbf{118} (2007), 217--233.

\bibitem{BE}
Y.~Bugeaud and J.-H.~Evertse,
\emph{On two notions of complexity of algebraic numbers},
Acta Arith. \textbf{133} (2008), 221--250.
\doi{10.4064/aa133-3-3}.

\bibitem{CL}
T.~Creutzig and A.~R.~Linshaw,
\emph{Orbifolds of symplectic fermion algebras},
Trans. Amer. Math. Soc. \textbf{369} (2017), 467--494.
\doi{10.1090/tran6664}. Formulas cited from
\href{https://arxiv.org/abs/1404.2686}{arXiv:1404.2686}.

\bibitem{Dar}
M.~Darling, \emph{A uniform lower bound for digit changes of $\pi$
in every integer base}, preprint,
\href{https://hexagonmath.org/2612.03143v1}{Hexagon 2612.03143v1} (2026).

\bibitem{Dav}
H.~Davenport,
\href{https://link.springer.com/book/9780387950976}{\emph{Multiplicative Number Theory}},
3rd ed., revised by H.~L.~Montgomery, Graduate Texts in Mathematics,
vol.~74, Springer, New York, 2000.

\bibitem{Go}
D.~Goel, \emph{The block complexity of algebraic numbers is effectively
superlinear}, preprint,
\href{https://hexagonmath.org/2612.01123v2}{Hexagon 2612.01123v2} (2026).

\bibitem{K12}
H.~Kaneko,
\href{https://pcwww.liv.ac.uk/~karpenk/JournalUDT/vol07/no2/07Kaneko35-11.pdf}{\emph{On the number of digit changes in base-$b$ expansions of algebraic numbers}},
Unif. Distrib. Theory \textbf{7} (2012), no.~2, 141--168.

\bibitem{K16}
H.~Kaneko, \emph{On the number of nonzero digits in the
$\beta$-expansions of algebraic numbers},
Rend. Semin. Mat. Univ. Padova \textbf{136} (2016), 205--223.
\doi{10.4171/RSMUP/136-14}.

\bibitem{KK}
H.~Kaneko and M.~Kawashima,
\emph{The digit exchanges in the rotational beta expansions of algebraic numbers},
J. Number Theory \textbf{241} (2022), 430--449.
\doi{10.1016/j.jnt.2022.04.002}.
Theorem numbering follows \href{https://arxiv.org/abs/1902.05349v3}{arXiv:1902.05349v3}.

\bibitem{M1}
M.~Moenius, \emph{Digit changes and ones in expansions of algebraic
irrationals}, preprint, December 2026. \doi{10.5281/zenodo.25216055}.

\bibitem{M2}
M.~Moenius, \emph{Algebraic irrationals have superpolylogarithmically
many digit changes}, preprint, December 2026.
Version~1, \doi{10.5281/zenodo.25231134}.
Version~2, \doi{10.5281/zenodo.25284858}.
Numbering follows version~2.

\bibitem{RW}
M.~Rubey and B.~W.~Westbury,
\emph{Combinatorics of symplectic invariant tensors},
Discrete Math. Theor. Comput. Sci. Proc., FPSAC 2015, 285--296.
\doi{10.46298/dmtcs.2508}.

\bibitem{Sha}
S.~Shafiei, \emph{Apolarity for determinants and permanents of
generic symmetric matrices}, preprint,
\href{https://arxiv.org/abs/1303.1860v3}{arXiv:1303.1860v3} (2021).

\bibitem{Wilson}
R.~M. Wilson,
\emph{A diagonal form for the incidence matrices of $t$-subsets vs.\
$k$-subsets}, European J. Combin. \textbf{11} (1990), 609--615.
\doi{10.1016/S0195-6698(13)80046-7}.
\bibitem{Yu1}
Y.-K.~Yu, \emph{The base-$b$ irrationality exponent of $\pi$ is one},
preprint, \href{https://arxiv.org/abs/2612.06532}{arXiv:2612.06532} (2026).

\bibitem{Yu2}
Y.-K.~Yu, \emph{Ridout's theorem for $\pi$},
preprint, \href{https://arxiv.org/abs/2612.11441}{arXiv:2612.11441} (2026).

\end{thebibliography}
\end{document}